\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\arx}[1]{arXiv~\texttt{#1}}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\bb}{\mathfrak b}
\newcommand{\cc}{\mathfrak c}
\newcommand{\mm}{\mathfrak m}
\newcommand{\el}{\mathfrak l}
\newcommand{\N}{\mathrm N}
\newcommand{\cB}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\author{}
\date{}
\newcommand{\kk}{\mathbf k}
\newcommand{\Nm}{\mathcal N}
\newcommand{\Mfr}{\mathfrak M}
\newcommand{\eng}{\operatorname{en}}
\newcommand{\Pic}{\operatorname{Pic}}
\title{Seven prime cubes and a problem of Prachar\\over number fields}
\author{Tianze Wang and Xiaodong Zhao}
\begin{document}
\maketitle
\vspace{-2.7em}
\begin{abstract}
We obtain asymptotic formulae for representations by seven prime cubes
and by prime powers of degrees $1,2,3,4$ over a fixed number field.
We give explicit local criteria at the primes above $3$ and derive
the required sixth moment estimate from the Witt polynomial identities
of Li and Zhai and the finite obstruction theorem.
\end{abstract}

\makeatletter
\begingroup
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{%
}
\endgroup
\makeatother

\section{Introduction}
Let $K$ be a fixed number field of degree $d=r_1+2r_2$, with ring of
integers $\OO$. Write $V=K\otimes_\Q\R$ and $d_v=[K_v:\R]$ at an
infinite place. We use ordinary absolute values and set
\[
 |x|_\infty=\max_{v\mid\infty}|x_v|,\qquad
 \Nm(x)=\prod_{v\mid\infty}|x_v|^{d_v},\qquad \N\aaa=[\OO:\aaa].
\]
An element $\pi$ is prime if $(\pi)$ is a nonzero prime ideal.
Fix a nonzero $n\in\OO$, positive at all real places, and put
$X=\Nm(n)$ and $L=\log X$. For either of the tuples
\[
 \kk=(3,3,3,3,3,3,3)\quad\text{or}\quad\kk=(1,2,3,4),
 \qquad s=\#\kk,\qquad \lambda=\sum_{j=1}^s k_j^{-1},
\]
let $R_\kk(n)$ count ordered representations
\begin{equation}\label{repr}
 n=\sum_{j=1}^s\pi_j^{k_j},\qquad
 \begin{cases}
 0<\pi_{j,v}\le n_v^{1/k_j}&(v\text{ real}),\\
 |\pi_{j,v}|\le |n_v|^{1/k_j}&(v\text{ complex})
 \end{cases}
\end{equation}
by prime elements, each with weight one. Let $R_\kk^*(n)$ count those
with pairwise distinct prime ideals. The regions in \eqref{repr}
include all totally positive representations in a totally real field.
At complex places we count in discs to keep the count finite.

Over $\Q$, Hua \cite{Hua} proved that every sufficiently large odd
integer is a sum of nine prime cubes. Prachar \cite{Prachar} represented
such integers by a sum of prime powers of degrees $1,2,3,4,5$.
Li and Zhai \cite{LZ} obtained asymptotic formulae for seven prime cubes
when $n$ is odd and $9\nmid n$, and for the first four powers in
Prachar's problem when $n$ is even. We extend both formulae to $K$.
The residue degree matters even above $2$. At a prime of norm~$4$,
for instance, each unit cube reduces to~$1$, and so does a sum of
seven unit cubes.

\begin{theorem}\label{main}
Uniformly as $X\to\infty$, the number of representations in \eqref{repr}
satisfies
\begin{equation}\label{mainas}
 R_\kk(n)=\frac{X^{\lambda-1}}{L^s}
   \left(C_{K,\kk}\SSS_\kk(n)+O_K(L^{-1})\right).
\end{equation}
The same formula holds for $R_\kk^*(n)$.
The constant $C_{K,\kk}$ in \eqref{constant} is positive. The singular
series is $\asymp_K1$ under the following conditions and vanishes otherwise.
For seven cubes the conditions are
\begin{align*}
 n&\equiv1\pmod\pp &&(\N\pp=2\text{ or }4),\\
 n&\equiv u_1^3+\cdots+u_7^3\pmod{\pp^{2e_\pp+1}},
 \qquad u_i\in\OO_\pp^\times &&(\pp\mid3,\ e_\pp=v_\pp(3)).
\end{align*}
For $(1,2,3,4)$ the sole condition is $n\equiv0\bmod\pp$ for every
$\pp$ of norm $2$.
\end{theorem}
The respective orders of the main terms on these classes are
$X^{4/3}L^{-7}$ and $X^{13/12}L^{-4}$. These tests concern local
solutions in units. When a local factor vanishes, a representation
using a generator of the obstructing prime ideal may still occur.

Both asymptotic formulae depend on the following estimate for cubic
Weyl sums. We work on the compact dual $\T=V/\OO^\vee$ of $\OO$, where $\OO^\vee$
is the inverse different. Write $e_\alpha(x)=\exp(2\pi i\Tr(\alpha x))$
and take Haar probability measure on $\T$.
\begin{theorem}\label{moment}
For $B\ge2$ and $|a_x|\le1$ one has
\begin{equation}\label{six}
 \int_\T\left|\sum_{\substack{x\in\OO\\|x|_\infty\le B}}
 a_x e_\alpha(x^3)\right|^6\dd\alpha\ll_{K,\eps}B^{3d+\eps}.
\end{equation}
\end{theorem}
For $a_x=1$ the moment counts equal sums of three cubes. The diagonal
alone contributes $\gg B^{3d}$. Since the ideal generated by the
six coordinates need not be principal, we scale it to a fixed
representative of its class. We then impose a linear congruence modulo
a large prime ideal. For almost every choice of the linear form, the
selected points on the cubic fourfold satisfy a further equation of
bounded degree (Proposition~\ref{sparse}). A uniform count on these
proper sections and a second moment over the forms yield \eqref{six}.

The difficulty is that \cite[Proposition~7.1]{LZ} treats integer
matrices, whereas our interpolation matrices have algebraic integer
entries. Taking digit expansions in an integral basis keeps the interpolation
centres in $\Z^\ell$ without multiplying the degree bound by $d$.
Section~\ref{algebra} then combines the Witt polynomial identities
of Li and Zhai \cite{LZ} with the finite obstruction theorem
\cite[Theorem~2.1]{FO}, applied over the totally imaginary field
$K(i)$ in the form of \cite[Theorem~4.3]{Eto}.

The circle method in Sections~\ref{minor}--\ref{major} uses only
\eqref{six} from this argument. The pointwise saving on the minor
arcs is logarithmic and cannot absorb $B^\eps$. Following Henriot
and Hughes \cite{HH}, we remove this loss at exponent $27/4$.
This leaves a quarter power of the cubic sum for the pointwise bound
in the seven-cube problem. In the mixed problem we use the eighth
moment on the minor arcs together with an $L^{8/3}$ bound for the
product of the quadratic and quartic sums. On the major arcs
Mitsui's theorem in the form of Kai \cite{Kai} supplies the prime
densities in both problems.

\section{The singular series and the archimedean factors}\label{local}
Equip $V$ with Lebesgue measure, using plane area at the complex places.
The symbols $D_K$, $w_K$, $h_K$ and $R_K$ denote the discriminant, number of roots of unity,
class number and regulator, respectively. The lattice covolume and
the logarithmically weighted prime density are
\[
 \Delta_K=2^{-r_2}\sqrt{|D_K|},\qquad
 c_K=\frac{w_K}{2^{r_1}\pi^{r_2}h_K R_K}.
\]
Let $g_{v,k}$ be the density of the image under $u\mapsto u^k$ of
Lebesgue measure on $(0,1]$ or the unit disc. On these sets it equals
\[
 g_{\R,k}(t)=k^{-1}t^{1/k-1},\qquad
 g_{\C,k}(z)=k^{-1}|z|^{2/k-2},
\]
respectively, and it vanishes off them. In the complex formula all
$k$ preimages have been included. With ordinary convolution put
\begin{equation}\label{constant}
 J_v=(g_{v,k_1}*\cdots*g_{v,k_s})(1),\qquad
 C_{K,\kk}=\Delta_K c_K^s\Big(\prod_{j=1}^s k_j\Big)\prod_{v\mid\infty}J_v .
\end{equation}
The factors are positive by integration near $1/s$ and finite by
Section~\ref{major}. At a real place the beta integral gives
$J_v=\prod_j\Gamma(1+1/k_j)/\Gamma(\lambda)$.

Let $q=\N\pp$, $U_\qq=(\OO/\qq)^\times$, $\varphi(\qq)=\#U_\qq$.
Put $h_\pp=1$ except for seven cubes at $\pp\mid3$, when
$h_\pp=2e_\pp+1$. Define
\begin{equation}\label{density}
 \sigma_\pp(n)=\frac{q^{h_\pp}}{\varphi(\pp^{h_\pp})^s}
 \#\{u\in U_{\pp^{h_\pp}}^s:\textstyle\sum_j u_j^{k_j}
                 \equiv n\bmod\pp^{h_\pp}\},\qquad
 \SSS_\kk(n)=\prod_\pp\sigma_\pp(n).
\end{equation}
For an additive character $\chi$ of exact conductor $\qq$ put
$C_j(\chi)=\varphi(\qq)^{-1}\sum_{u\in U_\qq}\chi(u^j)$.
The conductor is the largest ideal in the kernel. In the mixed problem
$C_1$ vanishes on nonsquarefree conductors. In the cubic problem the
unit cubes contain $1+\pp^{h_\pp}$ by Hensel's lemma. Their uniform
measure is invariant by addition of $\pp^{h_\pp}$, so the complete
unit sums vanish at larger conductor exponents.
At residue field level the multiplicative character expansion of a
power fibre and the Gauss sum bound give $|C_j|\ll_j q^{-1/2}$, with
$C_1=-1/(q-1)$. The sums of absolute products at good primes are
$O(q^{-5/2})$ and $O(q^{-3/2})$, respectively. Hence for $0<\xi<1/2$,
\begin{equation}\label{abs}
 \sum_\qq(\N\qq)^\xi\sum_{\cond\chi=\qq}
       \left|\prod_j C_{k_j}(\chi)\right|<\infty .
\end{equation}
Orthogonality with the factor $\chi(-n)$ gives \eqref{density}, and
shows the densities are unchanged at all larger exponents.
The tails of the Euler products are uniformly bounded away from zero, and each of the
finitely many remaining factors takes only finitely many values.

\subsection{The residue field tests}
For seven cubes and $\pp\nmid3$ put $A=(\F_q^\times)^3$.
For $q=2,4$ we have $A=\{1\}$. Otherwise
$|A|\ge(q-1)/3>\sqrt q-1$, so $A$ generates the field.
The additive span of $A-A$ is nonzero and stable under multiplication
by $A$, hence equals $\F_q$. If the additive stabilizer $H$ of $7A$
is proper, $A+H$ contains at least two cosets. Kneser's theorem gives
\[
 |7A|\ge7|A+H|-6|H|\ge4|A+H|\ge4(q-1)/3\ge q,
\]
a contradiction. In the mixed problem the linear variable ensures
lifting in every characteristic. Over $\F_2$ the sum is zero.
For odd $q$ set $u_2=u_4=1$ and choose $u_3=\pm1$ to leave $u_1\ne0$.
For even $q>2$ use the bijectivity of squaring to vary $u_2$.

\begin{proposition}\label{three}
At a prime above $3$ let $O=\OO_\pp$, $\mm=(\varpi)$, $q=3^f$.
If $f\ge2$, seven unit cubes represent $n$ over $O$ if and only if
$n\bmod3O$ is a cube, possibly zero. If $f=1$ the criterion is
\begin{equation}\label{test}
 n\equiv s_0+3t+t^3\bmod 3\mm^2,\qquad
 s_0\in\{\pm1,\pm3,\pm5,\pm7\},\quad t\in\mm .
\end{equation}
\end{proposition}
\begin{proof}
For $f\ge2$ necessity follows from Frobenius modulo $3O$.
Suppose $n\equiv a^3\bmod3O$. Choose four units of sum $a$ whose
cubes sum to $b\not\equiv n\bmod3\mm$, with two distinct residue
squares. If $\bar a\ne0$, use $x,a-x,c,-c$. The value
$b=a^3-3ax(a-x)$ can avoid the forbidden class because
$\bar x(\bar a-\bar x)$ is nonconstant for $\bar x\ne0,\bar a$.
Choose $\bar c^2\ne\bar x^2$. If $\bar a=0$, compare
$(1,-1,c,a-c)$ and $(1,1,c,a-2-c)$ with $\bar c\ne0,\pm1$.
The difference of their cube sums, second minus first, divided by $3$
reduces to $-2(1+\bar c)^2\ne0$.
Now choose three copies of a unit $y$ with
$y^3\equiv(n-b)/3\bmod\mm$. Changing the selected pair $u,v$ to
$u+h,v-h$ changes the sum by $3((u^2-v^2)h+(u+v)h^2)$.
The polynomial in parentheses has unit derivative at zero. Hensel's
lemma supplies the required $h\in\mm$.

For $f=1$ write $x_i=s_i+\varpi u_i$, $s_i=\pm1$,
$s_0=\sum s_i$, $U=\sum u_i$, $t=\varpi U$. Then
\[
 \frac{\sum x_i^3-s_0-3t-t^3}{3\varpi^2}
  =\sum s_i u_i^2+\varpi\,\frac{\sum u_i^3-U^3}{3}.
\]
The right side is an integral polynomial. Fix $U$ and choose four
positions with the same sign. Take the other three residues to be zero.
Using two, three or four nonzero residues among the four gives all
values of the signed sum of squares in $\F_3$, with any prescribed sum
of the residues by the choice of signs. Lift with sum exactly $U$.
Varying a nonzero and a zero position in opposite directions gives
a unit derivative. Hensel's lemma therefore gives every required value
on the right, proving \eqref{test}.
\end{proof}

In the unramified case the test is automatic for $f\ge2$, and is
$9\nmid n$ in $\Z_3$ for $f=1$. In $\Q_3(\sqrt{\pm3})$ take
$\varpi^2=\pm3$. Then $3t+t^3\bmod\varpi^4$ for $t=\varpi u$
equals $\varpi^3(\pm u+u^3)$. The plus sign gives all residues in
$\mm^3/\mm^4$, the minus sign just zero. The following counts are
for the modulus $\pp^{2e_\pp+1}$.
\[
\begin{array}{c|r|r}
 K_\pp&\text{admissible classes}&\text{all classes}\\ \hline
 \Q_3&24&27\\
 \Q_3(i)&729&729\\
 \Q_3(\sqrt3)&72&243\\
 \Q_3(\sqrt{-3})&24&243\\
 \Q_3(\sqrt[3]{3})&216&2187\\
 \Q_3(i,\sqrt3)&6561&59049
\end{array}
\]
For the last row $O/3O=\F_9[\varpi]/(\varpi^2)$, whose cubes form
the constant subfield. Thus $n=A+\varpi B$ must have $B\equiv0\bmod3$.

\section{Reduction of the sixth moment to a congruence}\label{reduction}
Orthogonality bounds the left side of \eqref{six} by the number of
solutions of
\begin{equation}\label{eq6}
 x_1^3+x_2^3+x_3^3=x_4^3+x_5^3+x_6^3 .
\end{equation}
First split the sum itself into dyadic intervals for all $|x_v|$,
separating zero. Since $|x_v|\ge B^{1-d}$ for nonzero $x$, there are
only logarithmically many ranges at each place. For radii $B_v$ put
$Y=(\prod B_v^{d_v})^{1/d}$. By Dirichlet's unit theorem a single unit carries the
whole piece into $|x_v|\asymp Y$ at every place. Its cube acts on
$\T$ by a measure-preserving automorphism. Minkowski's inequality in
$L^6$ reduces matters to six variables all of this size.

Fix integral representatives $\cc$ of the ideal classes. Write
$(x_1,\ldots,x_6)=\lambda_0\cc$ with
$|\lambda_{0,v}|\asymp(\N(x_1,\ldots,x_6))^{1/d}$.
Divide all coordinates by $\lambda_0$. They remain integral and
generate $\cc$. It suffices to prove a bound $O_\eta(B^{d(3+\eta)})$
for these tuples with all moduli $\asymp B$, for every small $\eta>0$.
Indeed take $B=Y/(\N(x_1,\ldots,x_6))^{1/d}$ and sum using
$\zeta_K(3+\eta)<\infty$. Bounded sizes can be absorbed in the constant.

Put $y=(x_1,\ldots,x_5)$, $z=x_6$, and
\[
 G(y)=y_1^3+y_2^3+y_3^3-y_4^3-y_5^3,\qquad
 L_a(y)=y_5+\sum_{i=1}^4a_i y_i.
\]
Since $G(y)=z^3$, valuations give $(y_1,\ldots,y_5)=\cc$.
Representatives of the same $[y]$ differ by units bounded above and
below at every infinite place. There are $O_K(1)$ choices, and at most
three choices of $z$ per $y$. Retain one representative in $\cA(B)$
for each $[y]$. Fix $\gamma=3+\eta$ and a prime element $\omega$
with $|\omega_v|\asymp B^\gamma$ at every place, available by Mitsui's
theorem \cite{Kai}. Write $\qq=(\omega)$, $Q=\N\qq\asymp B^{d\gamma}$.
For $a\in(\OO/\qq)^4$ write
$\cA_a=\{y\in\cA(B):L_a(y)\equiv0\bmod\qq\}$.

\begin{proposition}\label{sparse}
There is a fixed integer $D\ge1$, independent of $B$ and $\omega$,
such that, for all but $O(Q^3)$ choices of $a$, a nonzero homogeneous
form of degree $D$ over $K$ vanishes on $\cA_a$.
\end{proposition}

\subsection{Points on a proper section}
For any nonzero homogeneous form $R\in K[y]$ of fixed degree $D\ge1$
we have, uniformly in its coefficients,
\begin{equation}\label{sect}
 \#\{y\in\cA(B):R(y)=0\}\ll_{K,D,\eps}B^{3d+\eps}.
\end{equation}
First consider a linear relation in the six coordinates. If it involves
only one coordinate there are no solutions. Otherwise partition the
six variables into two triples, with a nonzero linear form on each.
Match both the linear and signed cubic sums. Cauchy's inequality reduces
the count to the larger of two counts of the form
\[
 \sum_{i=1}^3\epsilon_i(u_i^3-v_i^3)=0,\qquad
 c\cdot(u-v)=0,\qquad \epsilon_i=\pm1,\quad c\ne0 .
\]
A nonzero cubic difference $m$ has $O_\eps(B^\eps)$ representations
in the box. Indeed $(u-v)\mid(m)$, a fixed ideal has $O((\log B)^d)$
generators there by the unit theorem, and a given difference leaves
a quadratic equation. A zero cubic difference permits at most three
choices of $v$ per $u$. If some $u_i=v_i$, fixing one further pair and
using these two bounds gives $O_\eps(B^{3d+\eps})$ solutions.

Otherwise put $h_i=u_i-v_i$, $s_i=u_i+v_i$. There are $O(B^{2d})$
choices of $h$ by the linear relation, and
$3\sum\epsilon_i h_i s_i^2=-\sum\epsilon_i h_i^3$.
Fix $s_3$ to obtain $A s_1^2+C s_2^2=M$ with $AC\ne0$.
At most two choices of $s_3$ give $M=0$, each costing $O(B^d)$.
For $M\ne0$ use
\[
 (As_1+\sqrt{-AC}\,s_2)(As_1-\sqrt{-AC}\,s_2)=AM .
\]
The first factor generates a divisor of $(AM)$ in $K(\sqrt{-AC})$.
The degree is at most $2d$ and all conjugates are $B^{O(1)}$.
The rational divisor bound applied to the absolute norm gives
$O_\eps(B^\eps)$ ideal choices. The same bound for generators is
uniform in the varying field. Indeed the logarithms lie in a ball
of radius $O_d(\log B)$, and Northcott finiteness bounds the heights
of nontorsion units of bounded degree away from zero. Packing in the
logarithmic lattice and the bounded number of roots of unity suffice.

For general $R$ consider the smooth cubic fourfold
$Y:G(y)=z^3$ in $\mathbb P^5$. Projection to $\mathbb P^4_y$ is finite
and surjective. By the Lefschetz theorem \cite[Expos\'e XII,
Corollaire 3.7]{SGA}, $\Pic(Y_{\overline K})=\Z[\OO_Y(1)]$.
Every geometric component of $R=0$ on $Y$ has degree $3a$, $a\ge1$.
On a component not defined over $K$, rational points lie in an
intersection of distinct conjugates of dimension at most two.
The affine cone has dimension at most three and bounded degree.
Successive coordinate slicing gives $O_D(B^{3d})$ points, by slicing
each positive-dimensional irreducible component along a nonconstant
coordinate. A $K$-component with $a=1$ is a hyperplane section by
surjectivity on linear forms and descent. For $a\ge2$ apply
\cite[Theorem 1.11]{PS} to the geometrically integral threefold of
degree at least six and absolute projective height $\ll_K B$.
This gives $O_{K,D}(B^{3d})$ projective points. The total degree is
$3D$, proving \eqref{sect}.

\subsection{A second moment over the linear forms}
Assume Proposition~\ref{sparse}. Put $N=\#\cA(B)$ and
$r=\binom{D+4}{4}$. We may assume $N>B^{d(3+\eta/2)}$.
In a fixed complex embedding let $v_y$ be the column of degree $D$
monomials in $y$. Every complex hyperplane contains fewer than $N/(2r)$
of these columns for large $B$, by invariance of rank under extension
of scalars and \eqref{sect} with $\eps=d\eta/4$.

After an invertible linear transformation and normalization to unit
vectors $w_y$ one has $\sum w_y w_y^*=(N/r)I_r$. To see this minimize
$\sum_y\log(v_y^* M v_y)$ on positive Hermitian matrices of determinant
one. Along an escaping sequence take a convergent subsequence of top
unit eigenvectors. For all but at most $N/(2r)$ columns the quadratic
form is bounded below by a positive multiple of the top eigenvalue,
and for the others by a positive multiple of its $(1-r)$th power.
Thus a minimum exists. Differentiate along
$M^{1/2}\exp(tH)M^{1/2}$ for traceless Hermitian $H$.

For uniform $a$ let $I_y=\one_{y\in\cA_a}$. Its mean is $1/Q$.
Two distinct indicators have nonpositive covariance. The two equations
are independent unless their rows are proportional. Consistency in
that case would make all augmented minors vanish modulo $\qq$.
Their norms are $O(B^{2d})<Q$, so they vanish over $K$, contrary to
the choice of representatives. Thus for $S=(Qr/N)\sum I_y w_y w_y^*$,
\[
 \E\|S-I_r\|_{\rm F}^2=(Qr/N)^2
 \sum_{y,y'}\operatorname{Cov}(I_y,I_{y'})|w_y^*w_{y'}|^2\le Qr^2/N .
\]
By Proposition~\ref{sparse}, $S$ has deficient rank with probability
$1-O(Q^{-1})$, and then the squared Frobenius norm on the left is
at least one. Hence $N\ll Q$, as required for Theorem~\ref{moment}.

\section{The congruence argument over a number field}\label{algebra}
We prove Proposition~\ref{sparse}. We follow \cite[Sections 7--10]{LZ},
recording how the ideal class, the coefficient field and the height
normalization enter the argument.

\subsection{A sequence of integral points}
Put $m=5+\lceil16/\eta\rceil$, $n_0=4+5m$, $H=\log B$.
Choose representatives of the coefficients $a_i$ in $\omega$ times
a fixed bounded fundamental domain. Suppose Proposition~\ref{sparse}
fails. There is then a sequence with $B\to\infty$ of tuples
\begin{equation}\label{seq}
 x=(a,y_1,\ldots,y_m),\qquad
 y_j=l_j y'_j,\quad y'_j\in\cA_a,\quad l_j\in\Z,\quad 1\le l_j\le H,
\end{equation}
on which every nonzero polynomial over $K$ is eventually nonzero.
Indeed, otherwise enumeration and avoidance of successive finite products
give a nonzero polynomial vanishing on all these tuples for all large
$B$. Regard it as a polynomial in the $y_j$. A nonzero coefficient vanishes at
$O(Q^3)$ points of the coefficient grid by the root bound.
For any other $a$ the specialization is nonzero. If no form of its
degree $D$ (increased to at least one) vanished on $\cA_a$, then no
polynomial of degree at most $D$ could vanish on
$\bigcup_{l=1}^{D+1}l\cA_a$ unless identically zero. Interpolation in
$l$ separates the homogeneous parts, which can be multiplied by
monomials to attain degree $D$. Applying this to each block proves
the assertion.

Fix $0<b\in\cc\cap\Z$, let $t_j=bl_j$, and multiply the corresponding
sixth coordinates by $l_j$ to obtain $z_j$. There are $h_j,c_{ji}\in\OO$
such that
\begin{equation}\label{centres}
 L_a(y_j)=\omega h_j,\quad G(y_j)=z_j^3,\quad
 \sum_{i=1}^5c_{ji}y_{ji}=t_j,\quad
 (\omega)+(\textstyle\prod_j z_j)=\OO .
\end{equation}
Indeed write $b$ as a combination of the five coordinates of $y'_j$,
then reduce the last four coefficients modulo $y'_{j1}$ in a scaled
fundamental domain. The first is determined and all coefficients have
size $B^{O(1)}$ since $|y'_{j1,v}|\asymp B$. The last assertion holds
because $(\omega)$ is prime and $\Nm(z_j)<Q$. In particular
\begin{equation}\label{heights}
 d^{-1}\log\Nm(\omega)=\gamma H+O(1),\qquad
 d^{-1}\log\Nm(z_j)=H+O(\log H).
\end{equation}
The factor $b$ accounts for a possibly nonprincipal common ideal.

Choose $0<\delta<1/(2(5\gamma+6m))$. For large integer $A$ set
\[
 b_1=\lfloor(m-1-\delta)A\rfloor,\quad b_2=\lfloor(2-\delta)A\rfloor,
 \quad L_b=(1+\delta)A(4\gamma+5m),\quad D_b=\gamma b_1+mb_2 .
\]
Since $(m-1)\gamma+2m-(4\gamma+5m)=(m-5)\eta-15\ge1$, we may
choose rationals $L_0,\rho$ with
\begin{equation}\label{gap}
 0<\rho<1/4,\qquad L_b<L_0<(1-4\rho)D_b .
\end{equation}
The Witt length below is fixed before $A$.

\subsection{The polynomial identities and the finite obstruction}
In this subsection all congruences between polynomials refer to
truncated expansions in Witt coordinates. Let $s_w\ge2$ and $P=p^{s_w-1}$ for an auxiliary rational prime $p$.
In the ring $W_{s_w}(\F_p)=\Z/p^{s_w}\Z$ give slot $h$ weight $p^h$
and second weight $hp^h$ (the energy of \cite{LZ}).
Degree below means weighted degree unless otherwise indicated. Write
$D_\alpha g=[\Xi^\alpha]g(X+\Xi)$ with addition in the Witt ring.
Agreement through weight $w$ means equality of the coefficients of
increments of weight at most $w$ at the given centre.

We use \cite[Lemmas 8.1, 9.1 and 10.1, equations (9.1)--(9.6)]{LZ}.
For fixed $m,\delta$ choose $s_w$ sufficiently large and then $A$
sufficiently large. For all large $p$ there is a nonzero scalar polynomial
$g_p$ on $n_0$ Witt vectors of degree at most $(1+\delta)AP$ in each
vector. There is a nonzero polynomial $R_p$ of bounded ordinary degree
in the base slots such that, if $R_p(x_0)\ne0$, some $D_\alpha g_p(x)$
of increment weight at most $2n_0s_wP$ is nonzero. Here the subscript zero denotes the
base slot. For each such index
the three expressions
\begin{equation}\label{witt}
 \left(\prod_j t_{j,0}^{E_0P}\right)D_\alpha g_p(x),\qquad
 \omega_0^{b_1P}A_{1,\alpha},\qquad
 \left(\prod_j z_{j,0}\right)^{b_2P}A_{2,\alpha}
\end{equation}
agree through weight $P$ at centres satisfying the first three
identities of \eqref{centres}. Here $E_0$ is fixed and the quotients
have degree and energy $O(P)$. The congruences hold as polynomial
identities in the increments at such centres. In particular the
denominators used at the generic point in the proof of the cubic
identity do not require inverting a coordinate of an integral centre.

We use \cite[Theorem 2.1]{FO} in the form of
\cite[Theorem 4.3]{Eto} for a totally imaginary field $F$ and three
matrices. Write $n_v=[F_v:\Q_v]/[F:\Q]$, using absolute values extending
the ordinary ones on $\Q$. Fix $s_w,T_0,C_*,\rho$ and $0<\zeta\le1$.
For every sufficiently large integer $k$ and each fixed dimension
$\ell$ and bound $A_0$ there exist $N,H_{\min},\Lambda$, with $\Lambda>1$,
for which the following data cannot occur together.
\begin{enumerate}
\item There are $N$ points $z\in\Z^\ell$ of sup norm $\le\exp(2H'/k)$
with successive heights $H'$ starting at $H_{\min}$ or above and
increasing by factors at least $\Lambda$.
\item For every large multiple $T$ of $T_0$ there are matrices
$S_{z,a}$, $a=0,1,2$, over $\OO_F$ on disjoint row blocks, of common
size $r\times d'$ and rank $d'\ge1$, with $r/d'\le A_0$ and $r$
polynomially bounded in $T$. In maximum entry norm they satisfy
\[
 \log\max_a\|S_{z,a}\|_v\le3TH'\ (v\mid\infty),\qquad
 \sum_v n_v\min_a\log\|S_{z,a}\|_v\le-\zeta TH'.
\]
\item For each such $T$ at arbitrarily large primes $p$ with an
unramified degree-one place of $F$, each target $z_*$ admits a
$d'\times r$ polynomial matrix $\mathcal G$ of degree at most $C_*TP$
on $\ell$ Witt vectors over $\F_p$. Through weight $\rho TP$ one has
$\mathcal G(S_{z,0}-S_{z,a})=0$ at every $z$ and
$\mathcal G S_{z_*,0}=I_{d'}$ at $z_*$. Matrices are reduced at the
chosen place and centres use the integer map to the Witt ring.
\end{enumerate}

\subsection{Integer coordinates and algebraic coefficients}
Set $F=K(i)$, $i^2=-1$. This field is totally imaginary. Choose infinitely
many rational primes splitting completely in $F$, and at each choose
one place giving $\OO_F\to\Z_p\to W_{s_w}(\F_p)$.
After passage to a subsequence there is a nonzero $R\in K[x]$ such
that for every fixed integral $x$ with $R(x)\ne0$, eventually
$R_p(\bar x)\ne0$. Indeed take evaluation vectors of the monomials
up to the common degree bound. Choose a longest independent list
over $K$ whose points are simultaneous zeros after reduction for
infinitely many chosen primes. Full rank would force a fixed nonzero
determinant to vanish at infinitely many primes. Choose a nonzero
linear functional annihilating the list to define $R$ and restrict
to the indicated subsequence. An additional point outside its zero
set vanishing infinitely often would enlarge the list. By \eqref{seq}
the remaining tail of centres avoids $R=0$.

Let $k$ be large and $\theta=\lceil\exp(H/k)\rceil$. Expand each
integral basis coordinate of $a,y,\omega,z_j,h_j,c_{ji},t_j$ in
signed base-$\theta$ digits. For a quantity of size $B^{w+o(1)}$ use
$\lfloor kw\rfloor+2$ digits, padding with zeros. Use $w=\gamma$
for $a,\omega$, $w=1$ for $y,z_j$, $w=0$ for $t_j$ and fixed sufficiently
large bounds for the others. The base and all digits give a centre
$z\in\Z^\ell$. The digit polynomial of a field element is a sum of
the coordinate polynomials multiplied by integral basis elements.
Consequently its ordinary degree is at most $\lfloor kw\rfloor+2$.
The field degree changes the number of variables, with no factor $d$
in this degree bound.

Write $Z$ for the $\ell$ Witt variables and $V_0=Z_0^P$ componentwise.
For a digit polynomial $u$ we have $u(Z)_0^P=\bar u(V_0)$ since the
residue field is $\F_p$. The other slots of its coefficients are fixed
by the chosen local map. Put $g_1=\omega(Z)$, $g_2=\prod_j z_j(Z)$
as ordinary digit polynomials. Choose a finite list of centres and one
target. For every sufficiently large $p$ on the subsequence choose
the derivative nonzero at this target. Substitution in \eqref{witt}
gives polynomials $F_0,F_1,F_2$ agreeing through weight $P$ at every
centre and nonzero at the target, with
$\bar g_\nu(V_0)^{b_\nu}\mid F_\nu$ for $\nu=1,2$.
Substitution of Witt ring polynomials of ordinary degree $a$ multiplies
degree by at most $a$ and preserves the energy bound
\cite[Section 7.2]{LZ}. It also preserves agreement to the given
weight, since increments in slot $h$ have weight at least $p^h$.
Thus, for an integer $C>D_b+2$ independent of $k,p$,
\begin{align}
 \deg F_0&\le(kL_b+O(1))P,\qquad
 \deg F_a\le CkP,\qquad \eng F_a\le CP,\nonumber\\
 \deg_{\rm ord}(g_\nu^{b_\nu})&\le(C-1)k.\label{degree}
\end{align}
The first bound sums four contributions of weight $\gamma$ and $5m$
of weight one. The small multipliers contribute $O(P)$.

\subsection{The local height inequality}
Let $T_0$ clear the denominators of $\rho,L_0$. For a large multiple
$T$ of $T_0$ write $J=\rho T$, $L_0^*=L_0$, $L_1^*=L_2^*=C$, and
\[
 q_0=1,\qquad q_\nu(w)=g_\nu(w)^{b_\nu(T-3J)},\qquad
 N_a=kL_a^*T+J-\deg_{\rm ord}q_a .
\]
On disjoint row blocks, with other entries zero, set
\[
 S_{z,a}[(a,I),K']=[u^{K'}]\,q_a(z+u)(z+u)^I,\qquad
 |I|\le N_a,\quad |K'|\le J .
\]
These matrices have entries in $\OO_F$ and are independent of $p$.
Since $N_a\ge J$ and $q_a(z)\ne0$, translation and multiplication by
a unit in the truncated polynomial ring give full column rank.
There are $\binom{\ell+J}{\ell}$ columns and
$\sum_a\binom{\ell+N_a}{\ell}$ rows, so the ratio is bounded in terms
of $k$ and the fixed data.

At every infinite place
$\log\|S_{z,a}\|_v\le(L_a^*+\rho/k+o(1))TH$.
Indeed the coefficients contribute $O_k(T)$ to the logarithm and
the digits are at most $\theta$. Extracting an increment of degree at
most $J$ affects at most $J$ factors, so every entry of block $\nu$
is divisible by $g_\nu(z)^{b_\nu(T-4J)}$.
Use block zero at infinity and blocks one and two at the respective
disjoint finite supports given by \eqref{centres}. For $u\in\OO\setminus
\{0\}$ we have
$\sum_{v\nmid\infty}n_v\log|u|_v=-d^{-1}\log\Nm(u)$, also after
extension to $F$. By \eqref{heights} and \eqref{gap} we conclude that
\begin{equation}\label{saving}
 \sum_v n_v\min_a\log\|S_{z,a}\|_v
 \le (L_0+\rho/k-(1-4\rho)D_b+o(1))TH\le-\zeta TH',
\end{equation}
where $H'=(C+1)H$ and we may fix
$0<\zeta\le\min(1,((1-4\rho)D_b-L_0)/(2(C+1)))$ before choosing $k$.

\subsection{Interpolation at the chosen centres}
Set
\[
 \Phi_0=F_0^T,\qquad
 \Phi_\nu=\sum_{j=0}^J\binom Tj F_\nu^{T-j}(F_0-F_\nu)^j .
\]
The omitted binomial terms have increment weight exceeding $JP$
at each centre. The three polynomials agree through that weight
and have degree at most $kL_a^*TP$ and energy at most $CTP$ by
\eqref{degree}. In block $\nu$ extract
$\bar g_\nu(V_0)^{b_\nu(T-J)}$.
Divide the remaining base exponents by $P$ with remainder and restore
the factor. This expresses each polynomial as a sum of terms
$m(Z)Q(V_0)$ with
$\deg m\le CTP+\ell(P-1)\le(C+1)TP$ and
$\deg_{\rm ord} Q\le kL_a^*T$, for $T\ge\ell$. Positive slots
contribute at most their energy to $\deg m$.

At an integer centre use independent Witt increments $\Xi$ and ordinary
increments $w=\bar z+u$, truncating at weight $JP$ in $\Xi$ and
degree $J$ in $u$. Since $V_0-w=\Xi_0^P-u$, the Taylor expansion
of $Q(V_0)$ about $w$ needs only terms of degree at most $2J$.
At most $2J$ of the extracted copies of $\bar g_\nu^{b_\nu}$ are
affected. The Taylor coefficients can therefore be divided by
$\bar q_a(w)$ in the polynomial ring before evaluation. We obtain
simultaneously at all centres
\[
 \Phi_a(Z)=\bar q_a(w)\Psi_a(Z,w),\qquad
 \deg_w\Psi_a\le N_a-J,\quad \deg_Z\Psi_a\le(C+1+2\rho)TP .
\]
In the first degree bound, extracting degree $j$ in the Taylor
expansion lowers the coefficient degree by $j$ before multiplication
by $(V_0-w)^I$, $|I|=j$.

Invert the common truncated expansion at $z_*$ and translate back by
Witt subtraction. The resulting $U(Z)$ has degree at most $JP$.
For $|K'|\le J$ set
\[
 \mathcal G[K',(a,I)]=[w^I]\,U(Z)(w-\bar z_*)^{K'}\Psi_a(Z,w).
\]
The product $\mathcal G S_{z,a}$ has entries
$[u^{K''}]U(Z)(\bar z+u-\bar z_*)^{K'}\Phi_a(Z)$ through weight $JP$.
These are independent of $a$ and give the identity at $z_*$. The
degree is at most $(C+1+3\rho)TP<(C+3)TP$.

Apply the finite obstruction with $C_*=C+3$. All constants just fixed
are independent of $k$. Choose $k$ sufficiently large, then fix $\ell$
and the row-to-column ratio bound. With $N,H_{\min},\Lambda$ supplied
by that theorem choose $N$ centres on the tail of \eqref{seq} with
the required successive heights $H'$. The digits satisfy
$\|z\|_\infty\le\exp(2H'/k)$, the infinite matrix bounds are at most
$3TH'$ in logarithms, and \eqref{saving} gives the other height bound.
For each sufficiently large multiple $T$ the matrices are fixed first.
The same arbitrarily large split primes then work for all the finitely
many targets. This contradicts the obstruction, proving
Proposition~\ref{sparse} and hence Theorem~\ref{moment}.

\begin{remark}
A separate conditional route to \eqref{six} is available under weak
Bombieri--Lang over $\Q$, via the number field estimate of Davidson
and Wooley \cite[Theorem 1.2 and (3.1)]{DW} for degree three, with the
auxiliary degree taken sufficiently large. The preceding reduction
uses the two specified preprint inputs directly.
\end{remark}

\section{Cubic exponential sums on the minor arcs}\label{minor}
We use dual integral basis coordinates for the distance on $\T$.
For $Y\ge3$, $\ell=\log Y$ and $U\ge1$ put
\[
 \Mfr_Y(U)=\bigcup_{\substack{\cond\chi=\qq\\\N\qq\le U}}
      \{\alpha:|\alpha-\chi|\le UY^{-3}\}.
\]
An additive character with common denominator $q$ has conductor
dividing $(q)$ and hence of norm at most $q^d$.

\begin{lemma}\label{inverse}
Let $P_0$ be a real polynomial of degree at most $k$ on a fixed number
of integer intervals of lengths $H_i$. Suppose $0<\delta<1/2$,
$\min H_i\ge\delta^{-C}$ and
$|\E_x\exp(2\pi iP_0(x))|\ge\delta$. For some common integer
$1\le q\le\delta^{-C}$ the coefficients $c_\nu$ of degree $k$ satisfy
\[
 \|q c_\nu\|_{\R/\Z}\le\delta^{-C}\prod_i H_i^{-\nu_i}.
\]
Here $C$ may be taken sufficiently large in terms of the dimension
and degree.
\end{lemma}
\begin{proof}
If $\|h\alpha\|\le\Delta$ for at least $\sigma H$ integers
$1\le h\le H$ with $\Delta\le c\sigma$ and $H\ge C/\sigma$, two hits
have difference $1\le b\le2/\sigma$. Put $t=\|b\alpha\|\le2\Delta$.
If $t>0$, splitting into classes modulo $b$ bounds the number of hits by
$\ll b(1+Ht/b)(1+\Delta/t)\ll H\Delta+b\Delta/t$.
Absorption gives $\|b\alpha\|\ll\Delta/(\sigma^2 H)$, also true for $t=0$.

Fix $\nu_j>0$. Difference $k-1$ times along the coordinates prescribed
by $\nu-e_j$. At each step apply Cauchy's inequality in the other
variables and expand the square in the selected variable.
The inner boxes are intersections of translates, normalized by the
original volume. The final linear coefficient of $x_j$ equals
$(\prod_i\nu_i!)c_\nu\prod_l h_l$. Geometric summation shows that for
a proportion $\gg\delta^{O(1)}$ of steps $|h_l|<H_{i_l}$ its distance
to an integer is $\ll\delta^{-O(1)}/H_j$. Zero steps cost negligibly
by the length hypothesis. Fix the other steps on fibres retaining a
proportion $\gg\delta^{O(1)}$ of hits and apply the one-dimensional
assertion to the last step, selecting one common $b$ by pigeonholing.
Each repetition costs a fixed power of $\delta$ and gains the reciprocal
of the corresponding length. Absorb the factorials and multiply the
finitely many denominators. For $k=1$ use geometric summation directly.
\end{proof}

\begin{lemma}\label{primebound}
Let $\cB$ be a product of intervals $(0,b_v]$ and complex discs
$|x_v|\le b_v$, with $b_v\asymp1$. For every $A>0$ some $D$ gives
\[
 \sup_{\alpha\notin\Mfr_Y(\ell^D)}
 \left|\sum_{\substack{\pi\in Y\cB\\(\pi)\ {\rm prime}}}
 e_\alpha(\pi^3)\right|\ll_A Y^d\ell^{-A}.
\]
\end{lemma}
\begin{proof}
Remove the part with some $|x_v|<Y\ell^{-M}$ and smooth in a layer
of relative width $\ell^{-M}$, where $M>A+3$. The boundary error is
$O(Y^d\ell^{-M}+Y^{d-1})$ by counting fundamental cells.
Use $\Lambda((x))$ divided by $\log\Nm(x)$ in the weight. Higher prime
powers cost $O(Y^{d/2}\ell^{O(1)})$ by the unit lattice. Derivatives
of any fixed order in the scaled coordinates are $\ell^{O_M(1)}$.
Use Vaughan's identity on ideals at $U=\ell^T$,
\[
 \Lambda=\mu_{\le U}*\log\N+\Lambda_{\le U}
   -\mu_{\le U}*\Lambda_{\le U}*1+\mu_{>U}*(\Lambda_{>U}*1).
\]
The second term vanishes on the support.

For the last term fix an ideal $\cc$ in each inverse ideal class.
Write the first ideal $\aaa$ as $(a)\cc^{-1}$ with a single balanced
generator $a$ of $\aaa\cc$. Then $x=ab$, $a\in\cc$,
$b\in\cc^{-1}$ and the second ideal is $(b)\cc$.
Group by $A_0\le(\N\aaa)^{1/d}<2A_0$. In fixed lattice coordinates
the boxes have sides of orders $A_0,Y/A_0$, both $\gg\ell^{T/d}$.
The two ideal coefficients are separated and bounded by $O(\ell)$,
since $\Lambda*1=\log\N$. Extend by zero to the boxes. The smooth
weight in $a/A_0,bA_0/Y$ separates by Fourier expansion with sum of
absolute coefficients $\ll\ell^{O_M(1)}$ by $2d+2$ integrations by
parts. Absorb the linear phases into the coefficients.

A contribution $\gg Y^d\ell^{-A}$ forces a normalized bilinear average
of size $\gg\ell^{-C_1}$ with coefficients bounded by one, with $C_1$
independent of $T$. Two applications of Cauchy's inequality give
\[
 \E_{a,a',b,b'}e_\alpha((a^3-a'^3)(b^3-b'^3))\gg\ell^{-4C_1}.
\]
Choose $T$ sufficiently large and apply Lemma~\ref{inverse} to the
degree-six terms. All have common denominator $\ell^{O(1)}$ up to
errors $\ll\ell^{O(1)}Y^{-3}$ after multiplication by that denominator.
The corresponding products of basis elements span $K$ over $\Q$,
by fixing a nonzero $b$ and polarizing the cube. Inverting a fixed
rational matrix gives the required simultaneous approximation to
$\alpha$.

For the two short divisor sums the ideal $\aaa$ has norm $m\le U^2$.
There are $O(U^2)$ choices and the coefficients are
bounded by powers of $\ell$. Split $x\in\aaa$ into classes modulo
$m\OO$, writing $x=r+my$. Removing the smooth weight, including any
logarithm, by Fourier expansion again gives a large normalized box
average of size $\gg\ell^{-O_T(1)}$ if the sum is large.
Lemma~\ref{inverse} on sides $\asymp Y/m$ gives the conclusion on
absorbing $m^3$ into the denominator. Increasing $D$ covers all terms.
\end{proof}

\section{Mean values without a power loss}\label{removal}
\begin{lemma}\label{restrict}
For $F_a(\alpha)=\sum_{|x|_\infty\le C_0Y}a_x e_\alpha(x^3)$,
$|a_x|\le1$, and $M=Y^d$, one has
\[
 \int_\T|F_a|^{27/4}\dd\alpha\ll_{K,C_0} M^{27/4-3}.
\]
\end{lemma}
\begin{proof}
We adapt the large values argument of Henriot and Hughes \cite{HH}.
Choose a smooth nonnegative compactly supported product weight $\phi$
majorizing the indicated scaled box. Set
$K_0(\alpha)=M^{-1}\sum_{x\in\OO}\phi(x/Y)e_\alpha(x^3)$.
For any sufficiently small fixed $\tau>0$, Lemma~\ref{inverse} gives
$K_0\ll Y^{-c}$ off $\Mfr_Y(Y^\tau)$ for some $c>0$.
Indeed Fourier expansion of the cutoff adds only linear terms and
the cubic coefficients span the dual coordinates. On the arcs,
$\alpha=\chi+\beta$, $\cond\chi=\qq$, $Q=\N\qq\le Y^\tau$, one has
\begin{equation}\label{kernel}
 |K_0(\alpha)|\ll_\eps Q^{-1/3+\eps}
       \prod_v(1+Y^3|\beta_v|)^{-d_v/3}+O(Y^{-c}).
\end{equation}
Split into classes modulo $\qq$ and use Riemann sums on the finer
grid $Q\OO\subseteq\qq$. The error is $O(Q(1+Y^3|\beta|)/Y)$.
The normalized complete cubic sum modulo $\pp$ is $O(q^{-1/2})$.
For exponent $h>h_\pp$ the unit part vanishes by Section~\ref{local}.
The nonunit part is $q^{-1}$ times the normalized sum with exponent
$h-3$ if $h>3$, and $q^{-1}$ otherwise. The finitely many exceptional
initial exponents at primes over $3$ affect the constant only.
Multiplicativity gives the power of $Q$ in \eqref{kernel}.
On a smooth dyadic annulus $|u_v|\asymp R$ the phase has nonvanishing
gradient and rescaling followed by integration by parts gives
$O_A(R^{d_v}(1+Y^3|\beta_v|R^3)^{-A})$. Sum over $R$.

Let $E=\{|F_a|\ge uM\}$, $g=\one_E$ and $\mu=|E|$.
Integrate against the opposite phase on $E$ and apply Cauchy's
inequality in the coefficients with the majorant $\phi$. This gives
\[
 u^2\mu^2\ll\iint g(x)g(y)|K_0(x-y)|\dd x\dd y .
\]
For $u\ge Y^{-c'}$, $0<2c'<c$, absorb the error.
Take $r=25/8$ and choose $\eps,\xi>0$ with $(1/3-\eps)r>1+\xi$.
H\"older's inequality and \eqref{kernel} yield
\[
 u^{2r}\mu^2\ll\langle W*g,g\rangle,\qquad
 W(\alpha)=\sum_{\N\qq\le Y^\tau}(\N\qq)^{-1-\xi}
       \sum_{\chi\bmod\qq}w_Y(\alpha-\chi),
\]
where all additive characters are now included and $w_Y$ is the
periodization of $\prod_v(1+Y^6|\beta_v|^2)^{-rd_v/6}$.
Since $r>3$ this function and its derivatives are integrable.
Orthogonality and integration by parts give
\[
 |\widehat W(x)|\ll_A M^{-3}(1+|x|_\infty/Y^3)^{-A}D(x),
 \qquad D(x)=\sum_{\substack{\N\qq\le Y^\tau\\x\in\qq}}(\N\qq)^{-\xi}.
\]
Take $h=20$, $\tau h<3d$. For $R\ge Y^3$, expansion of $D^h$ involves
the least common multiple $\el$ of $h$ ideals, of norm at most $R^d$.
The shortest vector bound gives $O(R^d/\N\el)$ points in $\el$,
including zero. The resulting Euler factors are $1+O_h(q^{-1-\xi})$,
by grouping exponents by their maximum. Hence
$\sum_{|x|_\infty\le R}D(x)^h\ll R^d$, with the zero frequency included.

Writing $h'=h/(h-1)$, dyadic summation, H\"older and Parseval give
\[
 \langle W*g,g\rangle\le\|\widehat W\|_h\|\widehat g\|_{2h'}^2
 \ll M^{-3+3/h}\|\widehat g\|_\infty^{2/h}
               \|\widehat g\|_2^{2/h'}
 \le M^{-3+3/h}\mu^{1+1/h}.
\]
Thus $\mu\ll M^{-3}u^{-125/19}$. Since $125/19<27/4$, integration of
this bound gives the desired large values estimate. For smaller values
multiply \eqref{six} by $(Y^{-c'}M)^{3/4}$ and take $\eps<3c'/4$.
\end{proof}

\subsection{A mixed mean value}
Set $Y_j=X^{1/(dj)}$ and let $F_j$ be any sum of $e_\alpha(x^j)$
with coefficients bounded by one supported on $|x|_\infty\ll Y_j$.
We require
\begin{equation}\label{mixedmv}
 \int_\T|F_2|^4+\int_\T|F_2|^2|F_4|^4\ll XL^C,\qquad
 \|F_2F_4\|_{8/3}\ll X^{3/8}L^C .
\end{equation}
The second bound follows from the first by H\"older with weights
$1/3,2/3$ on the integrands.

For a fixed nonzero polynomial $P_1\in\OO[x_1,\ldots,x_m]$ and the
ideal divisor function $\tau$ we have
\begin{equation}\label{avtau}
 \sum_{\substack{|x_i|_\infty\le Z\\P_1(x)\ne0}}\tau((P_1(x)))
       \ll_{K,P_1} Z^{dm}(\log(2Z))^C\qquad(Z\ge2).
\end{equation}
For a nonconstant polynomial the norms are at most $Z^{C_0}$.
Discard the boundedly many prime factors exceeding $Z^d$ and group
the rest successively, starting a new group before the product exceeds
$Z^d$. Adjacent groups have product exceeding $Z^d$, so their number
is bounded. Submultiplicativity gives
$\tau(\aaa)\ll\sum_{\bb\mid\aaa,\ \N\bb\le Z^d}\tau(\bb)^{C_1}$.
Each class modulo $\bb$ contributes $O(Z^d/\N\bb)$ choices per
coordinate by the shortest vector bound. If $\rho(\bb)$ is the
proportion of zeros modulo $\bb$, it remains to sum
$\tau(\bb)^{C_1}\rho(\bb)$ up to norm $Z^d$.

For $b=\deg P_1$ choose a primitive integer direction on which the
top form is nonzero. A unimodular change gives leading coefficient
$a\ne0$ constant in one variable of degree $b$. Fix the others and
factor over a local splitting field. Valuation at least $j>v_\pp(a)$
forces distance from some root of valuation at least
$(j-v_\pp(a))/b$. All base-field arguments near that root agree
modulo $\pp^{\lceil(j-v_\pp(a))/b\rceil}$. Hence at good primes
$\rho(\pp^j)\le bq^{-\lceil j/b\rceil}$ and at the remaining primes
we still have geometric decay. Each good Euler factor is $1+O(1/q)$.
Mertens' theorem proves \eqref{avtau}.

For $k=2,4$ a nonzero difference $m=x^k-y^k$ has
$\ll L^C\tau((m))$ representations by first choosing $(x-y)$,
then a generator, then solving a polynomial of degree $k-1$.
For zero there are $O(Y_k^d)$ pairs. Fixing one pair and applying
\eqref{avtau} to $u^k-v^k$ gives $\int|F_k|^4\ll Y_k^{2d}L^C$.
For the second integral in \eqref{mixedmv} count
$x_1^2-x_2^2=y_1^4+y_2^4-y_3^4-y_4^4$.
A nonzero right side costs $O(Y_4^{4d}L^C)$ in total by \eqref{avtau}.
For zero multiply the fourth moment for $k=4$ by $O(Y_2^d)$.
Both bounds are $O(XL^C)$.

\section{The circle method and the asymptotic formula}\label{major}
Choose a unit $e$ so that $e^{24}n$ is balanced. Replacing
$\pi_i$ by $e^{24/k_i}\pi_i$ preserves the real signs, the conditions
in \eqref{repr} and the ideals. This is also a bijection on the local
unit classes with the target scaled accordingly. Thus we may suppose
$|n_v|\asymp X^{1/d}$. Let $\cB_j(n)$ be the corresponding domain
for a variable of degree $j$ and write $F_j$ for the unweighted sum
over prime elements in it. Orthogonality gives
\[
 R_\kk(n)=\int_\T e_\alpha(-n)\prod_i F_{k_i}(\alpha)\dd\alpha .
\]

\subsection{Minor arcs}
Set $U=L^D$, $\Mfr=\Mfr_{Y_3}(U)$, $\mm=\T\setminus\Mfr$.
Given $A>0$, Lemmas~\ref{primebound} and \ref{restrict} give for
$D$ sufficiently large
\[
 \int_\mm |F_3|^t\dd\alpha\le
 \sup_{\mm}|F_3|^{t-27/4}\int_\T|F_3|^{27/4}\dd\alpha
 \ll_A X^{(t-3)/3}L^{-A}\qquad(t=7,8).
\]
This treats seven cubes. In the mixed problem apply H\"older with
exponents $2,8/3,8$, using \eqref{mixedmv} and
$\|F_1\|_2\ll X^{1/2}$. Thus
\[
 \int_\mm|F_1 F_2 F_3 F_4|\dd\alpha
 \ll X^{1/2+3/8+5/24}L^{C-A/8}
 = X^{13/12}L^{C-A/8}.
\]

\subsection{Major arcs}
There are $O(U^2)$ centres, separated by $\gg U^{-2}$ since each
has a common denominator at most $U$. The arcs are disjoint and
of total measure $\ll U^{d+2}/X$. Choose a large $B_0$ and
$H_0>B_0+2$. Write $\delta_0=L^{-H_0}$ and let $\cB_j^\circ$
omit the part where any $|x_v|<\delta_0|n_v|^{1/j}$. Put
\[
 I_j(\beta)=\int_{\cB_j^\circ}
         \frac{e_\beta(x^j)}{\log\Nm(x)}\dd x.
\]
For $\alpha=\chi+\beta$ in a major arc,
\begin{equation}\label{ma}
 F_j(\chi+\beta)=c_K C_j(\chi) I_j(\beta)
                  +O_{K,D,B_0}(X^{1/j}L^{-B_0}).
\end{equation}
The lattice count for the deleted region is
$O(X^{1/j}\delta_0+Y_j^{d-1})$. The remaining prime norms are
$\gg X^{1/j}\delta_0^d$, hence the primes are coprime to $\qq=\cond\chi$.
Apply Mitsui's theorem in each reduced class
\cite[Theorem 1.2.1]{Kai}, with logarithmically weighted density
$c_K/\varphi(\qq)$. For clarity, after rescaling by $Y_j$ partition
into boxes of side $L^{-B_1}$. The boundary layer has volume
$O(L^{-B_1})$ and the phase and reciprocal logarithm have first
derivatives $\ll L^{O(D+H_0+1)}$. Take $B_1$ sufficiently large.
The error per box for logarithmic weights is
$O(X^{1/j}\exp(-c\sqrt L))$ for these logarithmic moduli, using the
Siegel bound for a possible exceptional term. This absorbs the number
of boxes and classes. Grid faces may be thickened by one fundamental
cell. Summing the constant approximations proves \eqref{ma}.

The cost of \eqref{ma} in the integral is
$\ll X^{\lambda-1}U^{d+2}L^{-B_0}$.
The remaining expression is $c_K^s$ times the series in
\eqref{abs} with the phases $\chi(-n)$, without absolute values or
the weight $(\N\qq)^\xi$, truncated at $U$, times
\begin{equation}\label{int}
 \int_{|\beta|\le U X^{-1/d}}e_\beta(-n)\prod_i I_{k_i}(\beta)\dd\beta .
\end{equation}

\subsection{The singular integral}
Choose $r_{j,v}^j=n_v$ with positive real roots. Put $x=r_j u$,
$\xi=n\beta$. Then
\[
 I_j(\beta)=X^{1/j}(j/L)\widehat f_{j,L}(\xi),
\]
where the Fourier transform has positive sign and $f_{j,L}$ is
the density under $u\mapsto u^j$ of the measure
\[
 \one_{\delta_0\le|u_v|\le1,\ u_v>0\ {\rm at\ real\ places}}
         \left(1+\frac jL\log\Nm(u)\right)^{-1}\dd u .
\]
The factor $j/L$ occurs once per variable. For $0\le a<b\le1$
the local unweighted transform satisfies
\[
 \left|\int_{a\le|u|\le b}e_{\xi_v}(u^j)\dd u\right|
 \ll_\eps (1+|\xi_v|)^{-\min(1,d_v/j)+\eps},
\]
with the positive half-axis understood at real places.
On $|u|\asymp R$ use the volume bound and integrate once in the
gradient direction, retaining the boundary term. This gives
$O(R^{d_v}\min(1,(|\xi_v|R^j)^{-1}))$, which sums to the displayed
bound. In the variables $-\log|u_v|$ every mixed derivative of the
weight in $a$ distinct variables is $O(L^{-a})$ on intervals of length
$H_0\log L$. Repeated partial summation therefore preserves the product
of the local bounds uniformly.

At a real place the sums of the decay exponents before $\eps$ are
$7/3$ and $25/12$. At a complex place they are $14/3$ and $19/6$.
Each exceeds $d_v$. Since the transformed region contains a ball of
radius $\gg U$, extension to the whole space costs $O(U^{-c})$ after
removing the scale factors. Multiplication by $n$ has determinant $X$,
so $\dd\beta=X^{-1}\dd\xi$. If $x=B t$ in an integral basis then
$|\det B|=\Delta_K$ and a density $f$ becomes $\Delta_K f(Bt)$.
Fourier inversion in the dual basis coordinates thus turns \eqref{int}
into
\[
 \frac{X^{\lambda-1}\prod_i k_i}{L^s}
 \left(\Delta_K (f_{k_1,L}*\cdots*f_{k_s,L})(1)+O(U^{-c})\right).
\]
In particular the covolume occurs exactly once.

Write $g_j=\prod_v g_{v,j}$ and choose $1/p_i=1-1/(k_i\lambda)$.
Then $\sum_i1/p_i=s-1$ and $g_{k_i}\in L^{p_i}$ even after multiplication
by any fixed power of $|\log\Nm|$. This follows by radial integration
since $\lambda>1$. The deleted part has norm $O(\delta_0^{c_1})$
for some $c_1>0$. Hence for large $H_0$,
$\|f_{k_i,L}-g_{k_i}\|_{p_i}\ll L^{-1}$.
Young's inequality and translation continuity show that the convolution
at $1$ equals $\prod_v J_v+O(1/L)$.
Take $D$ large for both the minor arcs and the tails
$O(U^{-c}+U^{-\xi})$ from inversion and \eqref{abs}.
Then take $B_0>(d+2)D+s+2$ and finally $H_0$ large.
This proves \eqref{mainas} for the unrestricted count.

\subsection{Eliminating associates}
If two prime elements generate the same ideal their ratio is a unit.
There are $L^{O(1)}$ possible ratios, since the norm lower bound one
and the upper bounds at all places imply inverse polynomial lower
bounds for the nonzero coordinates. For seven cubes fix the ratio
and one prime. By H\"older and \eqref{six} the remaining five variables
give $O(X^{5/6+\eps})$ choices. The total is $O(X^{7/6+\eps})$.
In the mixed problem, if the pair includes the linear prime, fixing
the remaining two variables leaves a nonconstant polynomial of degree
at most four. Otherwise choose the higher-degree member of the pair
and the remaining nonlinear variable. The linear prime is determined.
Both counts are $\ll X^{5/6}L^{O(1)}$. This proves Theorem~\ref{main}
also for $R_\kk^*$.

\section{Further consequences}
\subsection{A second term for totally real fields}
The preceding major arc estimates allow any fixed logarithmic saving
before the reciprocal logarithms are expanded. In a totally real field
the seven-cube formula, for either count, consequently reads
\begin{equation}\label{second}
 R_{(3,\ldots,3)}(n)=\frac{X^{4/3}}{L^7}
 \left\{C_{K,(3,\ldots,3)}\SSS_{(3,\ldots,3)}(n)
       \left(1+\frac{105d}{4L}\right)+O_K(L^{-2})\right\}.
\end{equation}
Indeed after the substitution $t=u^3$ the density multiplier is
$(1+\log\Nm(t)/L)^{-1}$. Expand through the linear term with remainder
$O(L^{-2}|\log\Nm(t)|^2)$ on the truncated set. The same $L^{p_i}$
bounds control the remainder, with $H_0$ enlarged. At each real place,
differentiating the Dirichlet integral shows that the mean of
$-\log t_i$ on the simplex with seven parameters $1/3$ is
$\psi(7/3)-\psi(1/3)=3+3/4$, where $\psi=\Gamma'/\Gamma$.
Summing over seven variables and $d$ places gives \eqref{second}.
With any prescribed finite number of terms the same proof uses
the corresponding power of $|\log\Nm(t)|$ in Young's inequality.

\subsection{Real signs and examples}
Theorem~\ref{main} extends to any nonzero target with the following
changes at each negative real place. For seven cubes take
$-|n_v|^{1/3}\le\pi_{i,v}<0$ for every $i$. Reflection preserves $J_v$.
For the mixed problem take $-4|n_v|\le\pi_{1,v}\le-|n_v|$ and
$0<\pi_{j,v}\le|n_v|^{1/j}$ for $j=2,3,4$. Replace $J_v$ by one, since
\[
 \int_{(0,1]^3}\one_{[-4,-1]}(-1-u_2^2-u_3^3-u_4^4)
             \dd u_2\dd u_3\dd u_4=1.
\]
All interval estimates survive reflection and fixed dilation. The
linear transform still has decay of order one and the unit balancing
preserves signs. The finite conditions are unchanged.

For positive targets the following are the complete finite tests for
a positive main term.
\[
\begin{array}{c|c|c}
 K&\text{seven cubes}&(1,2,3,4)\\\hline
 \Q& n\ \text{odd},\ 9\nmid n & 2\mid n\\
 \Q(i)& n\equiv1\bmod(1+i)& n\equiv0\bmod(1+i)\\
 \Q(\sqrt5)& n\equiv1\bmod2\OO&\text{all }n
\end{array}
\]
In the last field put $\theta=(1+\sqrt5)/2$. For large positive
integers $m$, $2m+\theta$ is totally positive and coprime to $2$.
Its reduction in $\F_4$ lies outside $\F_2$, whereas every cube lies
in $\F_2$. Thus it has a mixed representation but cannot be a sum of
any number of integral cubes. Both problems admit representations
by pairwise nonassociate prime elements for sufficiently large $2m+1$.

\section*{Acknowledgements}

This work is supported by the National Natural Science Foundation of China
(Grant Nos.\ 12571002, 12501007 and 12526407), Young Elite Scientists
Sponsorship Program by Henan Association for Science and Technology
(Grant No.\ 2026HYTP001), High-level Talent Research Start-up Project
Funding of Henan Academy of Sciences (Grant Nos.\ 241819033, 252019083 and
242019104) and High-level Achievement Award and Cultivation Project Funding
of Henan Academy of Sciences (Grant Nos.\ 20262319007, 20262319001 and
20262319003).

\section*{Declarations}

\noindent\textbf{Use of generative AI.} OpenAI's ChatGPT was used to
review the arguments in the original draft, develop parts of the exposition,
write the finite verification code and prepare the English manuscript.
% Supply verified author details, funding and other journal declarations before submission.

\bigskip
\noindent
\begin{minipage}{\textwidth}
\small
\textbf{Tianze Wang}\quad
{\texttt{wtz@ncwu.edu.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China\\
School of Mathematics and Statistics, North China University of Water Resources and Electric Power,\\
 Zhengzhou 450046, Henan, P. R. China

\textbf{Xiaodong Zhao}\quad
{\texttt{zhaoxiaodong@hnas.ac.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China
\end{minipage}


\begin{thebibliography}{99}
\raggedright
\bibitem{DW} M. Davidson and T. D. Wooley,
Bombieri--Lang, Hypothesis $K^*$, and Waring's problem over number
fields, Hexagon preprint \texttt{2612.01183v1} (2026).

\bibitem{Eto} T. Eto, Reading OpenAI's proof of the $abc$ conjecture:
arithmetic tensor geometry and the interplay of addition and
multiplication, Hexagon preprint \texttt{2612.01760v1} (2026).

\bibitem{SGA} A. Grothendieck, with an expos\'e by M. Raynaud,
\emph{Cohomologie locale des faisceaux coh\'erents et th\'eor\`emes
de Lefschetz locaux et globaux} (SGA~2), revised edition by Y.~Laszlo,
Documents Math\'ematiques, vol.~4, Soci\'et\'e Math\'ematique de France,
Paris, 2005, Expos\'e XII, Corollaire~3.7. 

\bibitem{HH} K. Henriot and K. Hughes, Restriction estimates
of $\eps$-removal type for $k$-th powers and paraboloids,
\emph{Math. Ann.} \textbf{372} (2018), nos.~3--4, 963--998.

\bibitem{Hua} L. K. Hua, \emph{Additive Theory of Prime Numbers},
translated by N. H. Ng, Transl. Math. Monogr., vol.~13,
Amer. Math. Soc., Providence, RI, 1965, reprinted 2009.

\bibitem{Kai} W. Kai, Notes on Mitsui's prime number theorem with
Siegel zeros, \arx{2209.11816v3} (2026).

\bibitem{LZ} J. Li and S. Zhai, Waring--Goldbach for cubes and Prachar,
Hexagon preprint \texttt{2612.02121v2} (2026).

\bibitem{FO} OpenAI, The $abc$ conjecture,
OpenAI Math Release, preprint, 11 December 2026, Theorem~2.1.
\texttt{https://github.com/openai/math/blob/main/preprints/}\allowbreak
\texttt{The-abc-conjecture-December-11-2026/paper.pdf}.

\bibitem{PS} M. Paredes and R. Sasyk, Uniform bounds for the number
of rational points on varieties over global fields,
\emph{Algebra \& Number Theory} \textbf{16} (2022), no.~8, 1941--2000.

\bibitem{Prachar} K. Prachar,
\"Uber ein Problem vom Waring--Goldbach'schen Typ~II,
\emph{Monatsh. Math.} \textbf{57} (1953), no.~2, 113--116.
\end{thebibliography}
\end{document}